\documentclass[11pt]{article}
\usepackage[T1]{fontenc}\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage[margin=1in]{geometry}\usepackage{microtype,xcolor,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[nameinlink]{cleveref}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\wsat}{\operatorname{wsat}}
\newcommand{\binomc}[2]{\binom{#1}{#2}}\newcommand{\dotunion}{\mathbin{\dot\cup}}
\hypersetup{pdftitle={Complement Erasures and Exact Weak Saturation for Complete Bipartite Graphs},pdfauthor={Robert Barritz},pdfsubject={AI-reviewed candidate; release preparation; AIM-R 2.4.2}}
\title{Complement Erasures and Exact Weak Saturation\\for Complete Bipartite Graphs}
\author{Robert Barritz}\date{10 October 2026\\\small Published preprint, candidate 2.0-candidate.2}
\begin{document}\maketitle
\begin{abstract}
At $n=s+t+1$, complement erasures translate weak saturation by a complete bipartite graph into sole-crossing cuts with one temporarily omitted vertex. We retain the two-fan construction and its exact difference-two family, and give a candidate uniform formula
$\wsat(3k+4,K_{3,3k})=(9k^2+9k+6)/2$ for every $k\ge2$.
The main lower-bound mechanism interprets the hyperforest potential of Akhmejanova, Vorobyev and Zhukovskii as a sum of structural deficits. A hypothetical sharp complement would have exactly one positive-cost event. Direct diamond ancestry and narrow terminal obstructions exclude every such event. The lower statement does not assume initial freeness; an explicit missing-spoke construction supplies initial freeness separately for the upper bound. We also develop structural tight completion, intrinsic witness width and a complete erasure dichotomy for pure diamond chains. All vertex sets remain fixed, including isolates. Broader recursive-attachment and additional-omission extensions are not claimed.
\end{abstract}
\noindent\textbf{Assurance status.} AI-reviewed candidate under AIM-R v2.4.2; published as a preprint on 10 October 2026. Edition 2.0-review.3 received scoped proof-aware AI acceptance on 10 October 2026. A fresh-context statement-only attack on both papers was subsequently fixed before any proposed proof was supplied to that reviewer. Its independent derivations and bounded searches are distinguished from universal conclusions it did not derive; a separately labelled proof-aware follow-up addresses the reported issues. This derivative updates assurance records and adds the explicit intended range $t>s\ge2$ to the gadget-obstruction proposition. No qualified human technical assessment or formalization is recorded; candidate claims have not met established-status requirements. Historical analytic and certificate premises remain where stated. The dated audit supplement binds the pre-correction copies and the current paper-specific assurance records.
\tableofcontents

\section{Introduction and principal statements}
All graphs are finite, simple and undirected. We use the convention that a weakly $F$-saturated spanning graph in $K_n$ is initially $F$-free, and every subsequent added edge creates an ordinary, not necessarily induced, copy of $F$. The minimum initial edge count is $\wsat(n,F)$.
Akhmejanova, Vorobyev and Zhukovskii \cite{AVZ} prove, for $t>s>2$,
\begin{equation}\label{eq:external-lb}
\wsat(s+t+1,K_{s,t})\ge\binom{s+t+1}{2}-(2s+2t-2).
\end{equation}
Their Theorem 1.2 gives equality in the coprime case and a gap of one complement edge otherwise. Their auxiliary hyperforest and its semi-invariant are the starting point of our uniform lower argument, and are credited to them.

\begin{theorem}[TF-D2; retained difference-two family]\label{thm:main}
For every $s\ge3$,
\[\wsat(2s+3,K_{s,s+2})=\binom{2s+3}{2}-(4s+2)=2s^2+s+1.\]
\end{theorem}
Its upper bound is the two-fan construction below, and its lower bound is \eqref{eq:external-lb}. Relative to the cited preprint, the additional numerical cases are even $s\ge10$; odd $s$ are coprime and $s=4,6,8$ are already exhibited there. This is a scoped comparison, not worldwide priority clearance.

\begin{theorem}[TF-UNIFORM; candidate uniform family]\label{thm:uniform}
For every $k\ge2$, every fully $(3,3k)$-erasable graph on the fixed $N=3k+4$ vertex set has at most $6k+3$ edges. Consequently,
\[\wsat(3k+4,K_{3,3k})=\binom{3k+4}{2}-(6k+3)=\frac{9k^2+9k+6}{2}.\]
\end{theorem}
The numerical upper bound is already available in the noncoprime part of the cited theorem. The contributions proposed here are a transparent missing-spoke construction and the stronger complement lower exclusion closing its one-edge gap for this family. The case $k=3$ includes the separately studied value $\wsat(13,K_{3,9})=57$, without needing its earlier census route.

\begin{theorem}[TF-CHAIN; pure-chain boundary]\label{thm:chain}
Let $C$ be a disjoint diamond $D_4=K_4-e$. Let $B$ be a root triangle with a single pure chain of $m\ge2$ diamonds: the first shares one root-triangle vertex, and each next diamond shares a nonparent vertex of its predecessor, with no other intersections, branches or edges. On the fixed $3m+7$ vertices, $C\dotunion B$ is fully $(3,3m+3)$-erasable if and only if at least one parent hinge has degree three in its diamond.
\end{theorem}
This is an erasure theorem, not an initial-freeness claim or a new weak-saturation formula. It exhibits the failure of broad recursive B-side diamond resistance, while leaving the direct-leaf lower lemmas intact.

The original chain-constructor/checker command-line entry guards had a POSIX portability defect: a zero exit code could occur without execution. A separately bound pathToFileURL correction is supplied and tested; graph acceptance predicates are unchanged. The separate packet intake checker is unaffected.

The September 2026 edition is preserved. This expanded published preprint replaces it as the recommended exposition. Paper-specific assurance is independent of the Rademacher paper's assurance.

\section{Structural tightness and the unique-cost identity}\label{sec:cost}
A \emph{structural} erasure permits arbitrary positive side sizes and zero or one omitted vertex. Induced restrictions preserve structural erasability: skip outside targets, restrict the cut, and regard an outside omitted vertex as no omission. Replay-and-skip also shows that any spanning edge-subgraph, and any residue after an arbitrary legal prefix, of a fully erasable graph is fully erasable on the same vertex set.

\begin{lemma}[TF-STRUCTURAL]
A structurally erasable graph on $q\ge2$ vertices has at most $2q-3$ edges. A tight such graph of order at least three is 2-connected; the tight graphs of orders two, three and four are $K_2,K_3,D_4$.
\end{lemma}
\begin{proof}
Put $f(1)=0$ and $f(q)=2q-3$ otherwise, and induct on order. Disconnected graphs are handled componentwise. A connected graph with a bridge separating orders $a,b$ has at most $f(a)+f(b)+1$ edges, strictly below $2q-3$ for $q\ge3$. In a bridgeless graph the first witness must omit $x$. The two induced children retaining $x$ have orders $a,b\ge2$, with $a+b=q+1$, and cover all edges except the target. Their bounds sum, with the target, to $2q-3$. This also proves every local induced bound.
A tight graph is connected. If it had at least two ordinary blocks, block-tree counting gives $\sum_Q(2|Q|-3)=2(q-1)-\#\{Q\}\le2q-4$, a contradiction. The small-order identifications follow by counting.
\end{proof}
The singleton cases in this induction matter; the shorter first-cut calculation alone would not cover disconnected graphs or bridge leaves.

Assume, towards a contradiction to Theorem~\ref{thm:uniform}, that a full prescribed-side order exists at $M=2N-4=6k+4$ edges. The graph is connected: a disconnected structurally erasable graph has at most $2N-5$ edges for this nonzero edge count.
Maintain induced connected hyperedges covering every remaining graph edge exactly once. Their vertex--hyperedge incidence graph is a forest. Initially the unique hyperedge is $V(H)$. After a target deletion, replace its hyperedge by the nontrivial connected endpoint pieces; singleton vertices remain in the forest. For every hyperedge containing the omitted vertex $x$, next split it into components after omitting $x$, adjoining $x$ back to each. These tree refinements preserve the forest and induce connected children. There is no exterior reconnection path, since such a path would create an incidence cycle.

Let $f_i,c_i,m_i$ count nontrivial hyperedges (of size at least two), components (including isolates), and graph edges, respectively. Set $\Psi_i=f_i+2c_i$ and $\chi_i=\Psi_i-\Psi_{i-1}-1$. Forest counting yields
\[\sum_F(|F|-1)=N-c_i.\]
The restricted structural bound therefore gives the exact nonnegative deficit
\begin{align*}
\Delta_i&=\sum_F\bigl(2|F|-3-e(H_i[F])\bigr)\\
&=2N-(f_i+2c_i)-m_i=1-\sum_{j\le i}\chi_j.\tag{UC}
\end{align*}
This identity uses the \emph{whole} fixed graph and the actual induced pieces.
If the target hyperedge stays connected, a legal sole-crossing target requires its omission refinement to create at least two children, so $\Delta f\ge1$ and $\chi_i\ge0$. If it splits into two endpoint pieces, $\Delta c=1$. If $b\in\{0,1,2\}$ pieces are nontrivial and later vertex refinements add $v\ge0$ hyperedges, then $\chi_i=b+v\ge0$.
At the end $f_M=0,c_M=N$, so the total cost is one. Exactly one event has $\chi_i=1$; every other event has zero cost. Before it exactly one hyperedge is deficient by one; afterwards every hyperedge is tight. A zero-cost move is either a connected target with one binary vertex split, or a $K_2$ deletion with no other split.

\subsection{Pre-cost modularity and direct ancestry}
Initially $N\equiv1\pmod3$. Before the cost, every hyperedge has order at least four and order one modulo three. Inductively a $K_2$ deletion is unavailable, so a cheap move gives a binary split. Every intact exterior branch contributes a multiple of three vertices excluding its hinge. The prescribed three-side contains a positive internal endpoint part; it can contain no nonempty whole branch or unrelated component of mass at least three. Hence its internal part has exactly three vertices and no old attachment. The daughter orders are four and $|F|-3$.

Condition on eventual full completion. Strengthen the state to one deficient active hyperedge $P$, with all other hyperedges direct unadorned $D_4$ leaves on it. An old leaf cannot be cheaply targeted: nonhinge closure leaves the rootward component containing $P$ of size at least four, an away part of at most two, and no small padding; hinge closure would need an additional split of $P$, hence positive cost. A cheap target in $P$ selects a bare triple. If its four-child is tight, it becomes a new direct $D_4$ and all old ports stay on the complementary deficient active.

The alternative transfers the deficit into that four-child $A$, leaving a tight complementary $R$. If $A-x$ is connected, retain only that connected triple and one bridge to $x$, together with $R$ and all old leaves. Erase the bridge using the triple as the three-side and any vertex of $R-x$ as omission. The residue is modular tight of order $3k+1$ beside a connected triple, excluded by Lemma~\ref{lem:modular}. If $A-x$ is disconnected, $A$ is a root triangle plus a bare root leaf. The narrow direct-paw lemma in Appendix~\ref{app:paw} excludes completion. Thus the strengthened ancestry is valid along a hypothetical full order; it is not unconditional closure under every legal move.

\begin{lemma}[TF-MODULAR]\label{lem:modular}
Let $s\ge2$ and let connected $C$ have all ordinary blocks structurally tight, of orders one modulo $s$ and at least $s+1$. Write $|C|=hs+1$ and let $b$ be its block count. Then $C$ alone is not fully $(s,(h-1)s)$-erasable when $h\ge2$. Nor is $C\dotunion B$ fully $(s,hs)$-erasable for any connected $s$-vertex $B$. At most $h-b$ moves occur, leaving positive edges.
\end{lemma}
\begin{proof}
Root the block tree at the omitted vertex. Every branch increment and every component of $C-x$ has positive order divisible by $s$. A target must omit a vertex in its own tight block, otherwise its block supplies an alternate endpoint path. The small endpoint part therefore has exactly $s$ internal vertices, no exterior attachment and no padding. Tight saturation replaces its block by tight children of orders $s+1$ and $q-s$, preserving modularity and increasing the block count by one. That count cannot exceed $h$.
Beside $B$, a target in $B$ omitted in $C$ has an endpoint mass strictly between zero and $s$, which cannot be padded by multiples of $s$. A target omitted in $B$ leaves only $s-1$ B-vertices for the small side, because intact $C$ is too large. Thus $B$ remains unchanged. The surviving C-edge count is at least $(2s-1)h$; in the disjoint case B retains at least $s-1$ edges. Replay-and-skip gives the spanning-supergraph version.
\end{proof}

\subsection{The complete first-cost partition}
Immediately before cost, $P$ has deficit one and all other blocks are direct $D_4$ leaves. Every old hyperedge has order one modulo three. The following list is exhaustive.
\begin{enumerate}
\item \emph{Bridge target.} Two nontrivial pieces cost at least two, and two singletons require an absent $K_2$. Thus one internal singleton $u$ and one tight remainder $R$ are left, with no vertex split. The singleton must carry at least one old diamond; otherwise its endpoint mass stays one modulo three under every allowed closure. Detached $C$ is a nonempty diamond windmill of order $3a+1$; the other component has a tight active of order divisible by three and direct leaves, total order $3l$, where $a,l\ge1$ and $a+l=k+1$. Appendix~\ref{app:tree} excludes this precise residue, including $l=1$ (a bare triangle).
\item \emph{Connected target in $P$, ternary split.} The surviving count saturates all three children. Their internal masses sum to zero modulo three. Residue multisets $(1,1,1)$ and $(2,2,2)$ have no proper positive selected subunion of residue zero and cannot give the three-side. For $(0,0,0)$ the whole graph is modular tight and Lemma~\ref{lem:modular} applies. For $(0,1,2)$, selecting the one/two pair forces bare masses one and two, a root edge plus a root triangle, with one attachment-active complement: Appendix~\ref{app:paw} applies. Selecting the mass-three child creates a root $D_4$ beside two tight actives of orders two and zero modulo three: Appendix~\ref{app:twoactive} applies, even when both large actives carry old leaves.
\item \emph{Connected target in an old $D_4$.} Its own binary split and a binary split of $P$ must share the diamond hinge. The selected diamond mass is one or two; the selected P-mass is the complementary two or one. Both are bare and create a paw. The complementary diamond child is an unadorned triangle or edge, while the complementary P-child is the sole attachment-active. Appendix~\ref{app:paw} applies.
\end{enumerate}
A connected target must itself refine, and total refinement increase is two. An untouched tight block cannot refine at omission because it is 2-connected. A targeted tight block cannot split ternarily: its three-child bound is $2q-5$, below its $2q-4$ surviving edges. These facts leave exactly the preceding rows. A small selected part never contains an old branch: a positive endpoint part plus three extra vertices would exceed three.

The narrow appendices give full terminal arguments. They use recursive diamonds only inside a detached frozen C-tree; B-side leaves remain direct and bare. They never invoke the rejected general PAW-STATE, CASEA-LIGHT or PAD statements. In the two-active bridge, the untouched root side has order at least six and the closure forces exactly \emph{one} detached $D_4$; in the earlier one-active bridge it may be a windmill and the triangle boundary must be retained. Confusing these interfaces would leave a gap.

All first-cost events contradict a full order. If a larger fully erasable graph existed, an arbitrary spanning $M$-edge subset would also be full by replay-and-skip. Therefore every full graph has at most $M-1=6k+3$ edges, without initial freeness. Complementing a weak-saturation sequence gives the matching lower inequality in Theorem~\ref{thm:uniform}.

\section{A uniform missing-spoke upper construction}\label{sec:spoke}
Put $t=3k$. Take hub $r$, path $p_1,\ldots,p_{t+1}=q$, and two further vertices $y,z$. Use all $t$ path edges, all hub spokes except $rp_t$, and triangle $qyz$. There are $2t+3$ edges.
\begin{enumerate}
\item For $j=1,\ldots,k$, close $r$, select $\{p_{3j-2},p_{3j-1},p_{3j}\}$, and erase $p_{3j}p_{3j+1}$.
\item Close $p_1$, select $\{q,y,z\}$, and erase $rq$.
\item Close $q$, select $\{p_t,y,z\}$, and erase $p_{t-1}p_t$, making $p_t$ isolated.
\item For each first $k-1$ path triple $a,b,c$, close $r$ and erase $bc$ with small side $\{a,b,p_t\}$, then $ab$ with $\{a,c,p_t\}$.
\item Close $r$ and erase the last path edge with small side $\{p_{t-2},p_t,p_3\}$. The first and last triples are distinct because $k\ge2$.
\item Close $q$ and erase every remaining spoke $rp_i$ with small side $\{p_i,y,z\}$.
\item Erase $yz,qy,qz$ by closing respectively $q,z,y$, using isolated $p_1,p_2$ to pad the target endpoint to three vertices.
\end{enumerate}
Each target is the sole crossing: prior triple boundaries have gone; hub spokes touch the omitted hub; later padding vertices are isolated or form the triangle's unclosed two-vertex component. The count is $2t+3$, so every edge is erased.
Initial freeness is separate. The hub/path core is 2-connected, despite its missing spoke. Omitting any vertex other than $q$ leaves the whole graph connected. Omitting $q$ leaves components of orders $t+1$ and two. No component union has order three when $t\ge6$. The ordinary complement is initially $K_{3,t}$-free and gives the upper equality.

\section{The diamond-chain boundary}\label{sec:chain-proof}
We prove Theorem~\ref{thm:chain} without a finite census premise. Two isolated vertices finish any 2-degenerate residue: choose a nonisolated vertex $v$ of degree at most two, put $v$ and the two isolates on the three-side, and close its second neighbor, or any spare vertex when its degree is one. Only the selected incident edge crosses. Repeat on the same fixed universe. A diamond chain is 2-degenerate, by peeling its terminal block while retaining its hinge; its root triangle and disjoint diamond are also 2-degenerate. Edge deletion preserves this property.

\subsection{Every all-degree-two chain resists}
When every parent hinge has degree two, retain the triangle induced by the three newly owned vertices of each diamond, together with the root triangle. These triples are disjoint and cover $B$, so the spanning subgraph is $C$ plus a triangle factor. It has no legal move. A C-target must close inside C; its endpoint parts then have sizes one and two, with only three-vertex components available as padding. A triangle target must close its third vertex; each endpoint component is a singleton, and the other triangles and C cannot supply two-vertex padding. Nonbridge targets cannot be sole crossings. Spanning-subgraph monotonicity excludes a full erasure of the original graph.

\subsection{Peeling a leading degree-two block}
Let the current root triangle be $r,a,b$. A degree-two-hinge diamond at $r$ has edges $ru,rv,uv,uz,vz$, and its suffix attaches to one of $u,v,z$. Close $u$, select $\{r,a,b\}$, and erase $rv$. Next close any vertex of C, keep the same three-side, and erase $ru$. Only the target crosses each time: suffix vertices stay large, or touch the omitted attachment vertex. The old root triangle is now a separate component; $uvz$ becomes the new root triangle. Repeat through the leading degree-two prefix, preserving the suffix and C.

\subsection{Obtaining two bare leaves}
At a degree-three parent hinge $r$, the nonroot diamond is a three-vertex path. Protect its suffix attachment vertex, or any nonroot vertex if there is no suffix. Close $r$ and erase the two path edges in leaf-first order away from the protected vertex; each small side is the separated path leaf plus $\{a,b\}$. The selected leaf has no suffix, and $a,b$ form the two-vertex padding component. After both moves two bare root leaves $L_1,L_2$ remain, while the protected vertex carries the suffix.
If a preceding degree-two block was peeled, use an external old triangle $x,y,z_0$: close $x$ and erase $rL_i$ with three-side $\{L_i,y,z_0\}$, for $i=1,2$. Two permanent isolates are obtained, so the 2-degenerate endgame finishes all remaining edges.

\subsection{The first block has degree-three hinge}
Now the suffix is nonempty because $m\ge2$. Produce $L_1,L_2$ as above, protecting the parent hinge $z$ of the second diamond. Close $r$, select $\{a,L_1,L_2\}$, and erase $ab$. The r-component is a four-leaf star with leaves $a,b,L_1,L_2$, joined by $rz$ to the remaining chain.
Choose as omission the next suffix attachment inside the second diamond if $m\ge3$, or any nonparent vertex of that diamond if $m=2$. Its other three vertices form the small side. A diamond minus any vertex is connected; the deeper suffix attaches through the omitted vertex. Thus $rz$ is the sole crossing, detaching the five-vertex star.
Close $b$, select $\{r,L_1,L_2\}$, and erase $ra$, making $a$ isolated. Close $L_2$, select $\{r,b,a\}$, and erase $rL_1$, making $L_1$ isolated. Finish by the two-isolate endgame. Every closed vertex returns after its target deletion. This proves the dichotomy for every attachment choice and every length $m\ge2$. The one-diamond case is deliberately excluded.

The finite corroboration covers all 32 specified length-three cases, all 128 length-four cases and eight additional controls: 154 full orders and 14 resistant states, 4,270 replayed moves and 219,256 terminal cuts. The separate matrix checker replays cuts and enumerates terminal witnesses. These domains corroborate the universal construction and do not replace it.

\section{Structural completion, intrinsic width and controlled lifting}\label{sec:width}
\begin{theorem}[TF-COMPLETE]
Every structurally erasable graph on a fixed $q\ge2$ vertex set has a structurally erasable tight spanning completion, adding exactly $2q-3-e(G)$ edges.
\end{theorem}
The full inductive proof is in the technical reading and its frozen structural source. Its operations complete first-cut children sharing one vertex, bridge-separated components with three crosslinks, and singleton components by degree-two extension. It preserves structural erasability and every induced sparsity bound. It does \emph{not} preserve prescribed-side erasure or initial freeness; those properties cannot be inferred from a tight completion.

For a structural witness, call the smaller side size its width. The intrinsic width $\sigma(G)$ minimizes the maximum width of a complete order, taking zero for edgeless graphs and infinity for resistant graphs.
\begin{theorem}[TF-WIDTH]
Choosing a least-width currently legal witness greedily computes $\sigma(G)$. Moreover $\sigma(G)\le1$ if and only if $\sigma(G)\le2$ if and only if G is 2-degenerate. Every finite value $w\ge3$ occurs.
\end{theorem}
\begin{proof}
At a fixed width threshold, any admissible deletion can be moved to the front of a complete order by replay-and-skip. Hence every greedy prefix retains a completion at width $\sigma(G)$; a stopped nonempty residue would contradict the same fact. For an omitted-vertex bridge, its two endpoint-component orders have minimum equal to the least possible witness width: other components may be placed on the opposite side. Searching all omission choices therefore gives a polynomial bridge implementation.
A 2-degenerate graph has a width-one order by closing one neighbor of a degree-two vertex and erasing its other edge. Conversely, consider the first targeted edge of an induced 3-core in a width-at-most-two order. If $W$ is its intersection with the small side, $1\le|W|\le2$. Core degree sum is at least $3|W|$, whereas internal edges, edges to the omitted vertex and the sole crossing give at most $|W|^2+1$, a contradiction.
For every $w\ge3$, take two fans on $w+1$ vertices sharing just one path endpoint $x$, and join their opposite endpoints. After omitting any vertex other than $x$, every surviving edge lies on a cycle; after omitting $x$ the crosslink is the only bridge, separating two components of order $w$. Thus the first witness has width $w$. Erasing it leaves two fans sharing x, a 2-degenerate graph, so $\sigma=w$. The full cycle case analysis and lifting statements are included in the technical reading. No graph has intrinsic width exactly two.
\end{proof}
These width statements concern this structural witness language. They do not optimize arbitrary weak-saturation hosts. The original conditional $(s,t)$ to $(s,t+s)$ lift is retained below; later bounded-side lifting and intrinsic-width equivalences are supplied in the technical reading, with their exact component-size hypotheses. They yield no automatic sharp noncoprime seed and no additional-omission theorem.

\section*{Retained two-fan and block constructions}
The following sections retain the complete symbolic constructions and rooted lift from the earlier edition, with current references and notation.
\section{Complement erasures}

It is convenient to work in the complement.  Put $n=s+t+1$ and let $H=\overline G$.  At any stage an edge $e\in E(H)$ is \emph{$(s,t)$-erasable} if there are a vertex $z$ and a set $S\subseteq V(H)\setminus\{z\}$ with $|S|=s$ such that $e$ is the unique current edge between
\[
  S\quad\hbox{and}\quad T=V(H)\setminus(S\cup\{z\}),
  \qquad |T|=t.
\]
We call $z$ the \emph{closed} or \emph{omitted} vertex.  Only $e$ is deleted; closing $z$ does not delete $z$ or its incident edges.

Deleting $e$ from $H$ is the same chronological operation as adding $e$ to $G$.  Since all other edges between $S$ and $T$ are already absent from $H$, they are already present in $G$; adding $e$ completes a $K_{s,t}$ with parts $S,T$.  Thus a complete erasure order in $H$, together with initial $K_{s,t}$-freeness of $\overline H$, is precisely a weak-saturation certificate.

For $n=s+t+1$, initial freeness also has a useful complement formulation.  A $K_{s,t}$ in $\overline H$ omits a single vertex $z$ and corresponds to a zero-edge cut $S,T$ of $H-z$ with $|S|=s$.  Equivalently, $H-z$ has a union of connected components of total size $s$.

\section{The two-fan construction}

Fix $s\ge2$.  Let
\[
  A=\{a_1,\ldots,a_s\},\qquad
  B=\{b_1,\ldots,b_s\},\qquad
  V=A\dotunion B\dotunion\{a,b,c\}.
\]
Let $H_s$ consist of two disjoint fans: the path
$a_1a_2\cdots a_s$ with hub $a$ adjacent to every vertex of $A$, and the path $b_1b_2\cdots b_s$ with hub $b$ adjacent to every vertex of $B$.  Add
\begin{equation}\label{eq:four-connectors}
  ca_1,\qquad ca_s,\qquad cb_s,\qquad a_sb_1.
\end{equation}
Then
\[
  |V(H_s)|=2s+3,\qquad |E(H_s)|=2((s-1)+s)+4=4s+2.
\]
The weakly saturated graph will be $G_s=\overline{H_s}$.

\subsection{Initial freeness}

The graph $H_s$ contains the cycle
\[
  a_1a_2\cdots a_sb_1b_2\cdots b_sca_1,
\]
which contains every vertex except the two hubs.  Each hub has at least two neighbors on the cycle.  Hence $H_s-v$ is connected for every vertex $v$: deleting a cycle vertex leaves a path to which both surviving hubs attach, while deleting a hub leaves the cycle and the other hub connected.  Consequently $H_s-v$ has no zero-edge cut with an $s$-vertex side.  The complement $G_s$ is initially $K_{s,s+2}$-free.

\subsection{A uniform erasure certificate}

Put $D=\{a_1,\ldots,a_{s-1}\}$.  Execute \cref{tab:two-fan} from top to bottom.  Complete each indexed row before moving to the next; path indices increase, while spoke indices may be taken in any order.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}c l l p{6.0cm}@{}}
\toprule
Stage & target & closed vertex & small side $S$ of size $s$\\
\midrule
1 & $ca_1$ & $a_s$ & $\{a\}\cup(A\setminus\{a_s\})$\\
2 & $a_sb_1$ & $b_s$ & $\{b\}\cup(B\setminus\{b_s\})$\\
3 & $ca_s$ & $a_1$ & $\{a\}\cup(A\setminus\{a_1\})$\\
4 & $cb_s$ & $b$ & $B$\\
5, $1\le i<s$ & $a_i a_{i+1}$ & $a$ & $(A\setminus\{a_i\})\cup\{c\}$\\
6, $1\le i\le s$ & $aa_i$ & $b$ & $\{a\}\cup(A\setminus\{a_i\})$\\
7, $1\le i<s$ & $b_i b_{i+1}$ & $b$ & $D\cup\{b_i\}$\\
8, $1\le i\le s$ & $bb_i$ & $c$ & $D\cup\{b_i\}$\\
\bottomrule
\end{tabular}
\caption{Complete chronological erasure certificate for $H_s$.}
\label{tab:two-fan}
\end{table}

\begin{proposition}\label{prop:two-fan-erase}
Every row of \cref{tab:two-fan} erases its target as the unique edge between the displayed small side and the corresponding $(s+2)$-vertex large side.  The table erases every edge of $H_s$ exactly once.
\end{proposition}

\begin{proof}
In stage 1, closing $a_s$ hides both $ca_s$ and $a_sb_1$, so only $ca_1$ crosses.  In stage 2, closing $b_s$ hides $cb_s$, while $ca_1$ has gone; only $a_sb_1$ crosses.  In stage 3 the first two targets have gone and closing $a_1$ hides $ca_1$, leaving only $ca_s$.  In stage 4 the closed hub $b$ hides all $B$-spokes, and $cb_s$ is the only remaining edge joining $B$ to the other side.  The residue is two disjoint fans and isolated $c$.

In stage 5, closing $a$ hides all $A$-spokes.  The predecessor of $a_i$ has already been removed, so $a_i a_{i+1}$ is the only current path edge leaving the distinguished $a_i$.  Stage 6 begins after every $A$-path edge is gone, so $aa_i$ is the only crossing edge.  At its end, $A\cup\{a,c\}$ is isolated.

The isolated set $D$ pads the small sides in stages 7 and 8.  Closing $b$ in stage 7 hides the spokes, and increasing order removes the predecessor of $b_i$, leaving only $b_i b_{i+1}$.  After the path is gone, only $B$-spokes remain, so stage 8 is immediate.  The number of erased edges is
\[
  4+(s-1)+s+(s-1)+s=4s+2=|E(H_s)|.
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Initial freeness and \cref{prop:two-fan-erase} give
\[
  \wsat(2s+3,K_{s,s+2})
  \le \binomc{2s+3}{2}-(4s+2).
\]
For $s\ge3$, substitute $t=s+2$ into \eqref{eq:external-lb} to obtain the reverse inequality.  The displayed simplification gives the asserted formula.
\end{proof}

\subsection{Every nonterminal connector works}

Replace only $a_sb_1$ by $a_sb_r$ and call the resulting graph $H_{s,r}$.

\begin{proposition}\label{prop:connector}
For every $s\ge2$ and $1\le r<s$, the complement of $H_{s,r}$ is initially $K_{s,s+2}$-free and the certificate in \cref{tab:two-fan} remains valid after replacing the stage-2 target by $a_sb_r$.  For $r=s$, initial freeness fails.
\end{proposition}

\begin{proof}
When $r<s$, the stage-2 endpoint $b_r$ belongs to
$\{b\}\cup(B\setminus\{b_s\})$, and all other displayed cuts are unchanged after the connector is erased.  For freeness, each fan remains connected after one vertex deletion.  The fans are linked by $a_sb_r$ and by the route $a_1cb_s$, with distinct endpoints in each fan, so deleting any one vertex leaves the whole graph connected.

For $r=s$, omit $b_s$ and set
\[
 S=\{b,b_1,\ldots,b_{s-1}\},\qquad
 T=\{a,a_1,\ldots,a_s,c\}.
\]
The two parts have sizes $s$ and $s+2$, and both links from the $B$-fan to the rest touch the omitted vertex.  No $H_{s,s}$-edge crosses, so the complement already contains a $K_{s,s+2}$.
\end{proof}

The source's Appendix~A graph for $(s,t)=(4,6)$ uses $r=2$.  Thus the source example itself is the first even member of a uniform working family; changing the connector was never necessary.

\section{Two block-construction theorems}

A graph is \emph{$2$-degenerate} if every nonempty subgraph has a vertex of degree at most two.  A $2$-degenerate graph on $q\ge2$ vertices has at most $2q-3$ edges.  For $q=2$, the equality graph is $K_2$.  For $q\ge3$, equality and removal of a vertex of degree at most two show inductively that the graph is obtained from a triangle by repeatedly adjoining a vertex with two distinct earlier neighbors.  In particular, every equality graph of order at least three is $2$-connected.

The next two theorems show that the fans in the main construction can be replaced freely.  Their four-edge connector patterns differ.

\subsection{A 2-connected class}

\begin{theorem}[Cross-linked blocks]\label{thm:cross-blocks}
Let $P,B$ be disjoint vertex sets of size $s+1$.  On each choose a $2$-degenerate graph with $2s-1$ edges.  Choose distinct $u,v\in P$ and distinct $w,z\in B$, add a new vertex $c$, and add
\[
  cu,\quad cv,\quad cw,\quad vz.
\]
The resulting $H$ has $4s+2$ edges, $\overline H$ is initially $K_{s,s+2}$-free, and all edges of $H$ are $(s,s+2)$-erasable.  Hence for $s\ge3$ the complement is extremal.
\end{theorem}

\begin{proof}
Both blocks are $2$-connected.  They are joined by $vz$ and by the path $ucw$, with distinct endpoints in each block.  Deleting any vertex therefore leaves $H$ connected, proving initial freeness.

Choose $b\in B\setminus\{w\}$.  Erase the four connectors in the order shown:
\[
\begin{array}{c|c|c}
\text{target}&\text{closed}&S\\ \hline
cu&v&P\setminus\{v\}\\
vz&w&B\setminus\{w\}\\
cv&u&P\setminus\{u\}\\
cw&b&B\setminus\{b\}.
\end{array}
\]
Block edges are internal to a side or touch the closed vertex; the earlier connector targets disappear exactly when needed.  The residue is the two blocks and isolated $c$.

To erase the first block, choose a current nonisolated vertex $p$ of degree one or two and a neighbor $q$.  If $p$ has another neighbor $r$, close $r$ and use
$S=(P\setminus\{p,r\})\cup\{c\}$; if $p$ has degree one, close $c$ and use $S=P\setminus\{p\}$.  In either case $pq$ is the unique crossing edge.  Repeat until the first block is empty.  Fix $D\subseteq P$ with $|D|=s-1$; its vertices are now isolated.  Apply the same degree-one-or-two peeling to the second block, using $S=D\cup\{p\}$ and closing the other neighbor of $p$, or $c$ in the degree-one case.  This erases all $4s+2$ edges.  The matching lower bound is \eqref{eq:external-lb}.
\end{proof}

\subsection{A cut-vertex amalgamation class}

\begin{theorem}[Cut-vertex amalgamation]\label{thm:amalgamation}
Under the same block hypotheses, choose distinct $u,v\in P$ and distinct $w,z\in B$, add $c$, and add
\[
  cu,\quad cv,\quad cw,\quad cz.
\]
Again $\overline H$ is initially $K_{s,s+2}$-free and weakly $K_{s,s+2}$-saturated with $|E(H)|=4s+2$ missing edges of $\overline H$.  It is extremal for $s\ge3$.
\end{theorem}

\begin{proof}
Here $c$ is a cut vertex.  Deleting $c$ leaves two components of size $s+1$, so no union of components has size $s$.  Deleting any other vertex leaves both blocks connected and at least one attachment from $c$ into each, so the residue is connected.  The component criterion proves initial freeness.

Erase $cu,cw,cv,cz$ in that order with closed vertices $v,z,u,w$ and small sides $P\setminus\{v\}$, $B\setminus\{z\}$, $P\setminus\{u\}$, $B\setminus\{w\}$, respectively.  Each target is the unique crossing connector.  The identical block-peeling endgame from \cref{thm:cross-blocks} then erases the two blocks.
\end{proof}

Every graph in \cref{thm:cross-blocks} is $2$-connected, while every graph in \cref{thm:amalgamation} has the cut vertex $c$.  Thus the two sufficient construction classes are disjoint under isomorphism.  They are not asserted to classify all extremal complements.

\subsection{A second infinite family}

The cut-vertex theorem explains a four-fan family first found computationally.  Begin with the $11$-vertex graph whose edges are
\begin{align*}
&\{0,2\},\{0,5\},\{0,7\},\{0,9\},\{0,10\},\{1,3\},\{1,6\},\{1,7\},\{1,8\},\\
&\{2,5\},\{2,10\},\{3,4\},\{3,8\},\{4,6\},\{4,7\},\{6,8\},\{7,10\},\{9,10\}.
\end{align*}
Removing vertex $7$ leaves the two five-vertex blocks
\[
 P_2=\{0,2,5,9,10\},\qquad B_2=\{1,3,4,6,8\},
\]
each with seven edges and each maximum-edge $2$-degenerate.  Vertex $7$ has two neighbors in each block.

For $k\ge2$, attach a fan of length $k-2$ at each ordered anchor/root pair
\[
  (0,9),\quad(1,3),\quad(2,5),\quad(6,8).
\]
At $(p,q)$, add a path starting at $q$ and join every new path vertex to $p$.  Two fans enlarge each block.  Each block then has $2k+1$ vertices and $4k-1$ edges and remains $2$-degenerate.  The vertex $7$ still has two attachments into each block.  Applying \cref{thm:amalgamation} with $s=2k$ proves that this structurally different four-fan family is extremal for every $k\ge2$.  This yields no new numerical values beyond \cref{thm:main}; it demonstrates substantial nonuniqueness of sharp complements.

\section{A conditional fixed-parameter lift}

The second direction pursued here is an operation from $(s,t)$ to $(s,t+s)$.  Its additional rooted hypothesis is exact and algorithmically testable.

\begin{definition}[Prefix-ready rooted complement]\label{def:prefix}
Let $H$ be an $(s,t)$-erasable graph and $r\in V(H)$.  The rooted graph $(H,r)$ is \emph{prefix-ready} if it has a legal erasure prefix such that
\begin{enumerate}[label=(\roman*)]
\item every small side in the prefix avoids $r$; and
\item in the residue, a union $D$ of connected components not containing $r$ has $|D|=s-1$.
\end{enumerate}
\end{definition}

\begin{lemma}[Greedy completeness]\label{lem:greedy}
For a fixed rooted input, repeatedly taking any legal erasure whose small side avoids $r$ decides exactly whether a prefix-ready state can be reached.
\end{lemma}

\begin{proof}
A still-present root-avoiding erasure remains legal after other edges are deleted.  The component-union goal is also monotone because components only split.  If a greedy run stopped although a successful prefix existed, consider the first edge of that prefix still present at the stopping state.  It would remain legal, a contradiction.  If none remained, the stopping residue would be a subgraph of the successful residue and would already contain the required component union.
\end{proof}

\begin{theorem}[Conditional iterative lift]\label{thm:lift}
Let $t>s\ge2$.  Suppose $H$ is connected, $(s,t)$-erasable, initially valid, and prefix-ready at $r$.  Choose an old vertex $p\ne r$.  Add new vertices $x_1,\ldots,x_s$ and the $2s$ edges
\[
  rx_i\ (1\le i\le s),\qquad
  x_ix_{i+1}\ (1\le i<s),\qquad
  px_s.
\]
The resulting graph $H^+$ is initially valid and $(s,t+s)$-erasable, and is prefix-ready at the same root.  The operation therefore iterates.  If $|E(H)|=2s+2t-2$ is the sharp erasure-edge count and $s>2$, every iterate is sharp by \eqref{eq:external-lb}.
\end{theorem}

\begin{proof}
First erase $px_s$, closing $r$ and using $S=\{x_1,\ldots,x_s\}$.  Run the old prefix with every new vertex placed on the enlarged large side.  Its witnesses remain legal because their small sides avoid $r$: the new path lies in the large side and each new spoke is internal there or touches the closed root.

Let $D$ be the $(s-1)$-vertex component union in the old residue.  Erase $x_ix_{i+1}$ in increasing order, closing $r$ and using $S=D\cup\{x_i\}$.  The predecessor path edge has gone, the spokes touch the closed root, and no old edge leaves $D$.  Then erase the spokes $rx_i$ in any order.  Close any old vertex $q\notin D\cup\{r\}$ and again use $S=D\cup\{x_i\}$.  The path is gone and $x_i$ has only its target.  Finally finish an old legal order, placing the now-isolated new vertices on every enlarged large side.  This erases all old edges and all $2s$ new edges.

For initial freeness, omit an old $v\ne r$.  Every component containing a new vertex also contains $r$ and all $s$ new vertices, so it is too large to belong to an $s$-vertex zero-cut side; any such side made only of old components would already violate validity of $H-v$.  If $r$ is omitted, the new path and its link to $p$ form a component of at least $s+1$ vertices, and the same argument applies.  If a new vertex is omitted, the connected old graph remains intact and every remaining new vertex attaches to $r$, so the residue is connected.

For the next iteration, stop after the new path and spokes are erased and before the old tail.  The same $D$ remains a component union avoiding $r$, all new vertices are isolated, and every small side used so far avoids $r$.  Thus the lifted graph is prefix-ready.  The edge count increases by $2s$, exactly the change in $2s+2t-2$ when $t$ increases by $s$.
\end{proof}

The prefix condition is substantive.  No root of either two-fan connector variant in the tested range, no root of the source's $(6,8)$ example, and no tested root of the four-fan family satisfies it.  The following obstructions explain why two simpler strategies cannot replace it.

\begin{proposition}[Gadget-first obstruction]\label{prop:gadget}
Let $t>s\ge2$, and let $H$ be $2$-connected on $s+t+1$ old vertices.  Add $s$ new vertices and exactly $2s$ edges, each incident with a new vertex, while retaining every old edge.  No $(s,t+s)$-erasure order can delete all new edges before deleting an old edge.
\end{proposition}

\begin{proof}
While all old edges remain, an internal new edge cannot be the first target.  Closing an old vertex leaves the connected graph $H-v$ on exactly $s+t$ vertices, so all old vertices must form the large side and all new vertices the small side; an internal new edge then does not cross.  Closing a new vertex leaves the connected old graph too large for either side.

Thus all $2s$ new edges would have to join old and new vertices.  For the first target, closing an old vertex again forces all $s$ new vertices onto the small side.  At most $s$ new edges touch the closed old vertex, so at least $s\ge2$ edges cross, contradicting uniqueness.
\end{proof}

\begin{proposition}[Unchanged-certificate obstruction]\label{prop:unchanged}
For the certificate in \cref{tab:two-fan}, no initially valid lift can erase every old edge first with exactly the same small sides while placing all new vertices on the enlarged large side and leaving all new edges present.
\end{proposition}

\begin{proof}
Every old vertex occurs in some small side of \cref{tab:two-fan}.  Hence any surviving old--new attachment would be an extra crossing edge at one of those steps.  With no old--new attachment, however, omitting any old vertex and placing all $s$ new vertices on the small side gives a zero-edge cut.  Initial validity fails.
\end{proof}

\section{Remaining questions and external-review priorities}
The uniform family closes a single noncoprime slice, not all noncoprime pairs. Sharp prefix-ready seeds for the original iterative lift remain unavailable in the tested construction classes. The chain theorem deliberately permits exactly one nonbranching chain and excludes its one-diamond boundary; neither arbitrary recursive B-side attachments nor two omitted vertices are imported into the lower proof. The narrow direct-leaf/tree distinction, the triangle boundary in the initial bridge, and the conditional two-active induction are the primary proof-review targets.

The bounded-side constructions extend the usable range of structured cores and give every finite intrinsic width except two. Their erasure and initial-freeness hypotheses are separate and their counts are not asserted optimal. The earlier finite prefix census and structural counterexamples remain in the supporting archive, with exact controls and historical claims distinguished from universal symbolic proofs.

\appendix
\section{Direct paw obstruction with one attachment-active block}\label{app:paw}
These proof appendices use the compact plain notation of the frozen technical notes. Each statement is restated with its exact attachment restrictions. The notes in the packet retain their original scope and dates.
\subsection*{Exact statement}

Fix k\(\ge\)2 and N=3k+4. Let H be connected on its fixed vertex set. Choose a root r and one designated structurally erasable tight ordinary active block R containing r, with |R|\(\ge\)2. Every other root block is an unadorned $K_2$, triangle or $D_4$ through r. Its nonroot vertices have no attachments, and distinct root blocks meet only at r.

Every block not containing r is an unadorned $D_4$ attached DIRECTLY at a nonroot vertex of R. Different such diamonds meet only at coincident R hinges. No diamond nonhinge vertex has an attachment. There are no other blocks, edges or vertices.

Choose three distinct designated vertices a,b,c outside R, each with its indicated root edge present. Require exactly one of the following paw presentations:

\begin{itemize}[leftmargin=*]
\item rab is a light root triangle and rc is a light root $K_2$; or
\item ra, rb and rc are three light root K2s.
\end{itemize}

In particular c is a bare root leaf in the first presentation. The designated vertices are unadorned. Additional root K2s, triangles and diamonds are permitted.

Then H is not fully (3,3k)-erasable.

A legal target uv closes x distinct from u,v, partitions the entire fixed vertex set minus x into sides of orders 3 and 3k, and has uv as the sole crossing edge. The closed vertex is omitted only from that crossing test and returns with its other incident edges after the target is erased.

Dependencies are elementary structural restriction/bound/tightness and fixed-vertex monotonicity, recorded below. No general PAW-STATE, PAD, CASEA-LIGHT, D3, arbitrary modular-C replacement, prescribed-side completion theorem, or finite census is invoked.

\subsection*{Elementary structural and monotonicity facts}

For any induced restriction of a structurally erasable graph on q\(\ge\)2 vertices, the edge count is at most 2q-3. Tight graphs of order at least three are 2-connected; tight order-two graphs are $K_2$. These facts follow from the structural bound and articulation/block counting and do not assume fan geometry or 2-degeneracy.

A target in a tight ordinary block Q of order q\(\ge\)3 must close a vertex x in Q: otherwise Q supplies an intact alternate endpoint path. Q-x is connected; a legal target is a bridge there and splits it into two positive internal parts p and q-1-p. The induced children retaining x have orders p+1 and q-p. They cover every edge of Q except the target. Their structural bounds sum to 2q-4, precisely the remaining count; both children are tight and connected. The ordinary incidence tree prevents exterior reconnection and makes these the new ordinary blocks.

A spanning subgraph of a fully erasable fixed-vertex graph is fully erasable, by replaying a full order and skipping absent targets. The result of ANY legal prefix of a fully erasable graph is also fully erasable, by the same replay-and-skip rule. Extra missing edges cannot create a crossing in an old witness cut. Thus it suffices to display a legal prefix to a nonerasable residue.

\subsection*{The conditional connected state and its separated components}

Assume for contradiction that H has a full order. Before its first ordinary disconnection retain the statement's form: one active tight R through r; all offroot blocks direct unadorned $D_4$ leaves on R; all other root blocks unadorned lights of orders two, three or four; and the three designated pawn root edges ra,rb,rc, with rab a light triangle or a,b,c root leaves.

For any x\(\ne\)r, every component of H-x not containing r has order divisible by three. If x is in R with |R|\(\ge\)3, R-x is connected and only $D_4$ branches at x separate, each with exactly three vertices. If R=ru=$K_2$ and x=u, its old $D_4$ leaves separate into size-three components. If x is a nonhinge offroot-diamond vertex, deleting it leaves that diamond connected to its hinge and hence to the root. If x is a nonroot light vertex, its light block minus x is root-connected, or its root $K_2$ disappears; that vertex has no attachments. These are all positions.

This assertion is about H-x BEFORE a target is erased; target endpoint parts are counted separately below.

\subsection*{The designated root edges, and all light $K_2$ edges, persist}

For a light root $K_2$ rv, a closure x distinct from r,v can only separate the singleton v after that edge is erased, together with unrelated components of orders divisible by three. Every side containing v but not r has order one modulo three, whereas both prescribed side sizes are divisible by three. Therefore no light $K_2$ root edge is legal. This includes rc and, once ab is absent, ra and rb.

While ab is present, targeting ra must close b; any other closure leaves the triangle's alternate endpoint path. The vertex b is unadorned, so H-b is connected. Erasing ra from H-b separates singleton a from all N-2=3k+2 remaining vertices. Neither endpoint side has a prescribed size, and no separate padding component exists. The same argument excludes rb by closing a. Thus the three designated root edges persist. The peripheral edge ab may be erased, and this turns the designated light triangle into two leaves without changing its root edges.

This separate step is necessary: for the rest of the nonroot-closure proof the intact four-vertex star on r,a,b,c is the protected root subgraph. It is not silently assumed intact when one of its own edges is targeted.

\subsection*{Root closures preserve the narrow state}

Let x=r. A target is not incident with r. It lies in R or in a root light block; an offroot diamond has an intact cycle if its closed vertex lies outside it.

First target R. Its two endpoint components are positive internal parts of R-r with any old $D_4$ leaves attached there. The selected endpoint part has at most three vertices. A nonempty old $D_4$ branch would add three to a positive internal part, so the selected part has no attachment. Write its internal size p in \{1,2,3\}. Padding by other root components is permitted: one triangle or two root leaves can supply two vertices; a root leaf can supply one; no particular padding classification is assumed or needed.

Tight binary saturation gives a child of order p+1\(\le\)4, hence a light $K_2$, triangle or $D_4$, and the complementary tight child of order |R|-p\(\ge\)2. Designate that complement as the new active block. All old offroot D4s stay directly on it, because none were attached to the selected internal part; any attachments at r were root lights already. The selected child is unadorned. The designated paw vertices are outside R, so none is consumed by the split, and all designated root edges remain.

Now target a light root block W. It has no attachments. A triangle's nonroot edge splits it into two root K2s. A degree-two-root $D_4$ has a nonroot triangle and no bridge target. A degree-three-root $D_4$ has a nonroot path and splits into a root $K_2$ plus root triangle. These children are unadorned light blocks. Light root $K_2$ targets are already excluded. If W is the designated triangle rab, erasing ab makes a,b root leaves as allowed. Thus every legal root-closed connected move preserves the narrow state.

\subsection*{Nonroot closures: active triple peels and inert diamonds}

Let x\(\ne\)r. A target in a block of order at least three must close a vertex of that block. In every remaining case x is distinct from a,b,c: closing a in its designated triangle can only target rb (already excluded), while ra and ab are incident with a and forbidden; the same holds for b; and c belongs to a light $K_2$, whose only edge is incident with c. If a,b have already become leaves, the same $K_2$ observation applies. A closure at a designated pawn vertex cannot target another block because that block has an intact alternate path, apart from the active $K_2$ bridge treated below. Thus, after the separately excluded designated root-edge cases, the star on r,a,b,c remains intact after the target is erased and after x is omitted.

For an active target, x is in R-r and hence is not a designated paw vertex. The root-containing endpoint component contains that star and has at least four vertices, so cannot be the three-side. The away endpoint component has a positive internal part, whole $D_4$ branches of mass three at its internal vertices, and possible unrelated $D_4$ components at x of mass three. Its selected internal part must have exactly three vertices, no attachment, and no nonempty padding. Saturation creates a new unadorned $D_4$ hinged at retained x; the complementary tight active block containing r has order |R|-3\(\ge\)2. All old $D_4$ leaves remain direct on that complement, including any hinged at x. The original direct-leaf ancestry is preserved, with no recursive nonhinge attachment.

For an offroot $D_4$ target, x is either its nonhinge or its hinge. A nonhinge closure leaves a rootward endpoint component containing the protected paw star, of order at least four, and an away endpoint part of at most two vertices; no one- or two-vertex padding exists. At a hinge closure both target endpoint parts lie inside the diamond and have orders one and two, if a bridge exists at all. The separate root component contains the pawn star and has order at least four; every other old leaf at that hinge supplies a component of order three. None can pad a positive one/two endpoint part to three. A degree-two-root diamond minus hinge is a triangle and supplies no bridge. Thus no offroot $D_4$ can be targeted.

For a light root triangle or $D_4$ target with x a nonroot vertex, a target involving a designated root edge was excluded separately. Every remaining case retains the intact pawn star in the rootward endpoint component. The away internal part has at most two vertices. Since x is unadorned, H-x is connected and there is no unrelated component to pad it. This is impossible. No light $K_2$ can be targeted by the preceding persistence argument.

Consequently every connected move in a hypothetical full order preserves the stated one-active, direct-$D_4$, light-root paw form. The statement does not require a fixed residue for |R|, and the proof does not infer one.

\subsection*{The first ordinary disconnection detaches one $D_4$}

A full erasure must eventually ordinarily disconnect the initially connected N>\allowbreak{}1 vertex graph. Blocks of order at least three are 2-connected. All light $K_2$ bridges are immutable. The first disconnecting target is therefore the active block R=ru=$K_2$.

Let C0 consist of u and its d directly hinged $D_4$ leaves. Let B contain r and every root light block. Before the bridge is erased, these are the two sides joined by ru. We have |C0|=1+3d, and |B| is divisible by three because |H|=1 modulo three. B contains the four distinct pawn-star vertices, so |B|\(\ge\)4 and consequently |B|\(\ge\)6.

Neither target endpoint r,u may be closed. If x is in B-r, it is an unadorned light vertex. B-x is connected, while the whole C0 endpoint component has order one modulo three. There is no other offroot component to change that residue, so no legal prescribed cut exists. In particular a bare u with d=0 cannot disconnect.

Hence x is in a diamond of C0 and is a nonhinge vertex. C0-x stays connected of order 3d; B is untouched. After ru is erased the only components in the witness graph are C0-x and B. Since |B|\(\ge\)6, the three-side must be C0-x, so d=1. The actual residue, where x returns, is one whole $D_4$ C disjoint from the light-root windmill B. Its order is |B|=N-4=3k\(\ge\)6.

No general modular detached component or multiple-component padding statement has been used.

\subsection*{Normalize B while keeping C untouched}

Let d be the number of root K2s in B, e the number of root triangles, and f its number of root diamonds. Then

\begin{itemize}[leftmargin=*]
\item B : =1+d+2e+3f=3k,
\end{itemize}

so d+2e is congruent to two modulo three. The designated paw contributes either one leaf and one triangle or three leaves, hence d+2e\(\ge\)3 and thus d+2e\(\ge\)5.

Close r for every following move and put the stated three vertices on the small side, all others on the large side. C lies wholly on the large side. Its four vertices do not interfere with any witness.

If at least two root triangles remain, erase one triangle's peripheral edge using one endpoint and both vertices of another triangle as the small side. This turns the target triangle into two root leaves. If just one triangle remains, the congruence and lower bound imply d\(\ge\)3, so erase its peripheral edge using one endpoint and two root leaves. Repeating removes all root triangles and leaves at least five root leaves. Existing root edges are never erased and leaves can be reused as padding.

For every degree-three-root diamond, its nonroot graph after closing r is a three-vertex path. Erase a path end edge using the singleton endpoint and two existing root leaves as the small side. It becomes one root leaf and one root triangle. Erase that triangle's peripheral edge using one endpoint and two existing root leaves. Thus it becomes three root leaves. Repeat. Degree-two-root diamonds remain unchanged.

All displayed cuts have exactly one crossing target: the padding pair is either a whole triangle's nonroot component or two isolated leaves when r is omitted. Every other nonroot component lies on the large side. The resulting B0 remains connected on 3k vertices and consists of at least five root leaves and unadorned degree-two-root diamonds.

\subsection*{Direct terminal obstruction}

The residue is C=$D_4$ disjoint from connected B0, with |B0|=3k\(\ge\)6, at least five root leaves, and only degree-two-root diamonds besides them. This is exactly the terminal state checked in TF-AUDIT-FROZEN-$D_4$, but the check is repeated here so that no broader theorem is imported.

A C target closed outside C leaves an alternate path. Closed inside C, it has one/two endpoint parts in connected C-x, while intact B0 has at least six vertices and cannot supply padding. Thus C has no legal move.

For a B0 root-leaf target rv, a closure in C leaves C-x connected on three vertices; the B0 endpoint components have orders one and 3k-1\(\ge\)5, and neither can be padded to three. A closure in B0 distinct from r,v leaves B0-x connected (x is another root leaf or a nonhinge diamond vertex); deleting rv then gives singleton v and a root component of order 3k-2\(\ge\)4, with intact C of order four. Neither can be on the three-side. Closing r or v is forbidden.

A B0 diamond target must close within that diamond. Closing r leaves its nonroot triangle and no bridge. Closing a nonroot vertex leaves a possible rootward endpoint component containing r and the at least five root leaves, hence at least six vertices; its away endpoint part has at most two vertices and intact C of order four cannot pad it. Thus no diamond target is legal.

There is no legal edge in the residue. Fixed-vertex legal-prefix monotonicity contradicts the assumed full erasure. This proves TF-AUDIT-DIRECT-$D_4$-PAW.

\section{Frozen diamond-tree residue, including the triangle boundary}\label{app:tree}
\subsection*{Statement}

Let a,l\(\ge\)1 with a+l\(\ge\)3. Let C be a connected graph of order 3a+1 whose ordinary blocks are all four-vertex diamonds $D_4$=K4 minus one edge. Equivalently, C is a nonempty tree of diamond blocks; attachments at several vertices of a block and recursive diamond attachments are allowed within C.

Let B be disjoint from C, connected of order 3l, and have the following exact ordinary blocks: one designated structurally erasable tight active block R of order q\(\ge\)3 divisible by three, and any number of direct unadorned $D_4$ leaves. Each leaf meets R exactly at its hinge, different leaves meet only at coincident hinges, and no nonhinge leaf vertex has an attachment. No other vertices or edges occur.

Then C disjoint union B is not fully (3,3(a+l-1))-erasable on its fixed N=3(a+l)+1 vertices. All vertices, including each closed vertex, remain available after a move. The restriction a+l\(\ge\)3 keeps the statement within the original k\(\ge\)2 application.

Only elementary structural restriction/bound/tightness facts are premises: induced restrictions of a structurally erasable graph are structurally erasable; on p\(\ge\)2 vertices they have at most 2p-3 edges; tight order at least three implies 2-connectedness. Tight order three is a triangle and tight order four is $D_4$. Neither CASEA-LIGHT, D3, PAD, PAW-STATE, nor a general modular-tight-C theorem is a premise of this corollary. The B-side argument follows the freshly written TF-AUDIT-FROZEN-$D_4$ proof, with the changes below made explicit.

\subsection*{Elementary freezing lemma for C}

A tree of diamond blocks has |C|=1+3a. Root its ordinary block/articulation incidence tree at any vertex x in C. Each component of C-x consists of a first diamond minus x, of order three and connected, together with further diamond increments of three. Hence every component of C-x has order divisible by three. Similarly, every branch beyond a hinge of any designated diamond contributes a multiple of three vertices, excluding that hinge.

Suppose every connected component outside C has order divisible by three. Then no C edge can be erased. Let its containing diamond be Q. A closure outside Q leaves an alternate endpoint path inside Q. A closure x in Q leaves Q-x connected on three vertices. If the target is a bridge of Q-x, its two positive internal endpoint parts have orders one and two. In C-x after target deletion, exterior diamond branches add only multiples of three to these parts, and any unrelated C components also have orders divisible by three. Outside components likewise have orders divisible by three. A cut side containing exactly one target endpoint consequently has order one or two modulo three. Neither prescribed side is possible. If the target is not a bridge of Q-x, its internal alternate path already forbids the move.

Thus C is frozen whenever the outside components all have order divisible by three. This covers connected B of order 3l, a bare triangle, and the two-triangle residue below. This is an exact diamond-tree argument, with no replacement by an arbitrary modular tight component.

\subsection*{Fixed-vertex monotonicity}

A spanning subgraph of a fully erasable graph is fully erasable: replay a full order and skip missing targets. A retained target remains the sole crossing of its original cut. The same rule shows that any legal prefix from a fully erasable graph leaves a fully erasable spanning graph. Consequently a nonerasable spanning subgraph, or a legal prefix to a nonerasable graph, excludes a full erasure of the original graph.

\subsection*{Reduction to the active triangle}

C stays intact while B has its connected form. Every B block is 2-connected. A target in a B block must therefore close a vertex of that block; a closure in C cannot target B.

If q\(\ge\)6, a target in a $D_4$ leaf is impossible. A nonhinge closure leaves a rootward endpoint component containing intact R of order at least six and an away part of size at most two. A hinge closure leaves R minus its hinge of order at least five, whole other leaf components of order three, and target internal parts of orders one and two. In either case C is intact connected of order at least four and no one-/two-vertex padding exists.

For an R target, its closure x is in R. Its endpoint parts gain only multiples of three from old $D_4$ leaves; unrelated leaf components at x have order three, and C is too large for the small side. The selected positive internal part must therefore be exactly three vertices, with no attachment or padding. The two induced children retaining x have structural bounds summing to the exact remaining R edges, so both are tight. Their orders are four and q-3; they are an unadorned $D_4$ and the new active tight block, with all old leaves still attached directly to the latter or at x. The connected B form persists.

Every legal move at q\(\ge\)6 lowers q by three. A full erasure must therefore reach q=3, since stopping earlier leaves C and positive B edges.

\subsection*{Triangle with zero or one $D_4$ leaf}

At q=3 the active triangle edges are inerasable: closing its third vertex gives target endpoint masses one plus multiples of three, separate $D_4$ components of order three, and C of order at least four. A closure outside the triangle leaves a cycle.

If there are no $D_4$ leaves, B is the bare triangle of order three. C is frozen, and no triangle target can close inside its triangle and pad a singleton endpoint by two vertices, since intact C is too large. There is no legal move. This is the boundary missing from the single-$D_4$-C lemma with l\(\ge\)2.

If there is one $D_4$ leaf, B has order six. Let y be its hinge on the active triangle yst. If y has degree three in the $D_4$, retain the spanning star K\_\allowbreak{}(1,5) in B. C plus that star has no legal move. C is frozen. For a star edge closed in C, every C-x component has order divisible by three, while the star endpoint components have orders one and five; their residues cannot form a three-side. For a star edge closed at another star leaf, the endpoint components have sizes one and four, and intact C has order at least four. Closing the center is forbidden for an incident target. Spanning-subgraph monotonicity gives the contradiction.

If y has degree two in its $D_4$, write its edges yu,yv,uv,uz,vz. Close u, take small side \{y,s,t\}, and erase yv. Then close any vertex of C, take the same small side, and erase yu. The second large side consists of triangle uvz and all of C minus its closed vertex, and has exactly 3(a+1) vertices, as prescribed when l=2. The residue is C and the two disjoint triangles yst and uvz. C is frozen because both outside component orders are three. A triangle target must close its third vertex, leaving a singleton endpoint with no two-vertex padding; the other triangle has order three and C has order at least four. Hence this residue has no legal move. Legal-prefix monotonicity excludes the original graph.

\subsection*{Triangle with at least two $D_4$ leaves}

A leaf target with nonhinge closure has a rootward component containing the active triangle plus at least one other entire $D_4$ increment, hence order at least six; its away endpoint part has at most two vertices. Intact C has order at least four, so this is impossible.

For a leaf target closed at its hinge y, the $D_4$ must have degree three there, giving a path split of internal masses one and two. The other two active-triangle vertices supply an available component of order two only if all $D_4$ leaves attach at y. Other $D_4$ components have order three and C is too large. Therefore any legal move in this stage creates a windmill through y with one bare root leaf and two root triangles, plus the other unadorned root D4s. If no such move exists, the graph already has no legal move.

Normalize this windmill while closing y throughout. Erase the first triangle peripheral edge using one endpoint and both nonroot vertices of the second triangle as the small side. Erase the second triangle peripheral edge using one endpoint and two resulting root leaves. There are now at least five root leaves. For each root-degree-three $D_4$, erase one end edge of its nonroot path using the singleton endpoint and two retained root leaves; erase the resulting triangle peripheral edge the same way. These witnesses erase exactly their targets and retain all root spokes; the padding leaves are reusable. Root-degree-two D4s are left intact. C stays connected and intact on the large side throughout.

The final B0 has the same order 3l, at least five root leaves, and only root-degree-two $D_4$ blocks. It has no legal move beside C. C is frozen. A B0 root-leaf target closed in C has endpoint masses one or 3l-1 plus components of C-x divisible by three, so cannot form a three-side. Closed in B0, its singleton endpoint is opposite a root component of size 3l-2\(\ge\)4; intact C also has order at least four. A remaining $D_4$ target must close in its block. Closing y leaves a triangle and no bridge; closing a nonroot vertex leaves a rootward endpoint component containing y and at least five leaves, with the away part of size at most two and no small padding. Thus C plus B0 has no legal move.

The legal normalization and monotonicity complete the proof.

\section{The exact two-active interface}\label{app:twoactive}
The single-diamond terminal call below is the case $a=1$ of Appendix~\ref{app:tree}; its exact original rederivation is also supplied in the packet.
\subsection*{Statement}

Fix k\(\ge\)2 and N=3k+4. Two structurally erasable tight blocks A,B meet exactly at r, with orders 2 and 0 modulo 3 and minima 2,3 respectively. Every remaining block is a $D_4$ attached directly at one vertex of A or B, with no nonhinge attachment. At least one $D_4$ is attached at r. The graph has no other edges or vertices. Then it is not fully (3,3k)-erasable on the fixed original vertex set.

Use elementary structural restriction and the bound e(Q)\(\le\)2|Q|-3. Tight Q of order at least three is 2-connected. The paw obstruction used below is the new TF-AUDIT-DIRECT-$D_4$-PAW, whose designated triangle case explicitly includes a bare $K_2$ leaf. The final bridge uses the separately proved TF-AUDIT-FROZEN-$D_4$. Both have direct elementary proofs; this route does not call the broader inherited PAW-STATE, CASEA-LIGHT or PAD statements.

\subsection*{Binary saturation}

Condition on a hypothetical full order. In a tight block Q, a nonbridge target must close x in Q. Q-x is connected and its target is a bridge with positive internal parts p and |Q|-1-p. The two children retaining x cover every edge of Q except the target. Their structural bounds sum to 2|Q|-4, the remaining edge count, so both are tight. No exterior path reconnects them because the ordinary block incidence graph is a tree. This justifies using the children as ordinary blocks.

\subsection*{First exceptional event}

Maintain the original two-active form only along a hypothetical full completion. An ordinary move peels exactly three bare internal vertices from an active block and creates an unadorned $D_4$. Its complementary active has order reduced by three; both residues and all old ports are preserved. Existing root diamonds persist under such moves.

Consider the first move that is not such a peel. The following table exhausts its possibilities before any disconnection.

\begin{itemize}[leftmargin=*]
\item Target and closure : Consequence
\item Active block, x\(\ne\)r : The rootward endpoint component contains an intact root $D_4$ and has at least four vertices. Every other branch cut off at x has mass divisible by three. The selected positive internal part must be exactly three, without a port or padding. This is ordinary.
\item Offroot $D_4$, nonhinge x : Its rootward component contains the retained root $D_4$ and cannot be the three-side; its away part has at most two vertices and no one/two padding exists. Impossible.
\item Offroot $D_4$, hinge x\(\ne\)r : The separate root component contains the root $D_4$ and has at least four vertices, so cannot pad either target endpoint part. Other whole diamond masses are three, while target parts are one/two. Impossible.
\item Root $D_4$, x\(\ne\)r : The rootward component contains intact A union B, of order at least four. The away part is at most two and no separate padding exists. Impossible.
\item Active block, x=r : The chosen positive internal part p is 1,2,3 and has no attachment. p=3 is ordinary. p=1 needs exactly a bare B=triangle as padding; p=2 needs exactly a bare A=$K_2$. The newly selected child and that minimal active are a bare paw. The complement is the only attachment-carrying active; TF-AUDIT-DIRECT-$D_4$-PAW excludes completion.
\item Root $D_4$, x=r : Degree-two root leaves a triangle, so no bridge target. Degree-three root leaves a path with parts one/two. Required padding forces a bare opposite active triangle/$K_2$. The split $D_4$ supplies a paw and the other active is the only attachment-carrying block. TF-AUDIT-DIRECT-$D_4$-PAW excludes completion.
\end{itemize}

Why the padding assertions are exact: after closing r, each other root diamond is a whole component of mass three. For an active target there is only one other active branch, of mass |Q|-1 plus three per leaf. It has mass one or two exactly when it is a bare $K_2$ or triangle. For a root-$D_4$ target both active branches are untouched: their masses are respectively 1 and 2 modulo three. Only the first can supply mass one, and only the second can supply mass two; two distinct one-vertex active padding components cannot occur. The other target endpoint cannot be padding because the target must cross. No internal vertex selected on the three-side can carry an old leaf, which would add at least three vertices to a positive part.

In active root moves with p=1 or p=2, the complementary active is actually of order 1 modulo 3 and at least four: A has order at least five when p=1 is possible, and B has order at least six when p=2 is possible. TF-AUDIT-DIRECT-$D_4$-PAW permits these orders. In root-$D_4$ moves, the remaining designated active may be $K_2$ or triangle; TF-AUDIT-DIRECT-$D_4$-PAW explicitly permits order at least two. Reclassification adds only unadorned light root blocks.

This is a conditional exclusion argument. Legal paw-producing moves really exist, so an unconditional preservation claim would be false.

\subsection*{The first ordinary disconnection}

A full erasure of the initially connected graph must eventually disconnect it. All blocks of order at least three are 2-connected, B cannot become an edge because its order stays 0 modulo 3, and there is no other $K_2$ before the first exceptional event. Thus the disconnecting target is A=ru=$K_2$.

Let C contain u and the d direct $D_4$ leaves at u. The other component T contains B and all other leaves. It has order divisible by three and at least six, because it contains B and a retained root diamond.

The closed vertex cannot be an endpoint. If it lies outside C, the u endpoint component has order 1 modulo 3 and every unrelated offroot component has order divisible by three. It cannot be on either prescribed side. Hence the closure lies inside an unadorned leaf of C. Omitting that nonhinge vertex leaves C-x connected of order 3d. T is intact and connected. After ru is erased, these are the only two components in the witness graph. T cannot be the three-side because it has at least six vertices. Therefore 3d=3 and d=1.

The actual graph after the move is a single intact $D_4$ disjoint from T: closing x was temporary. T consists of the tight active B of order 0 modulo 3 and only direct unadorned $D_4$ leaves. TF-AUDIT-FROZEN-$D_4$ excludes full erasure of precisely this graph. Fixed-vertex legal-prefix monotonicity contradicts the hypothetical full order.

This proves the stated candidate using structural facts, the explicit direct-$D_4$ paw theorem and the new frozen-$D_4$ obstruction. It makes no post-disconnection connectedness assertion and no assumption of a fan or 2-degenerate active parent.

\section{Complete structural tight-completion proof}\label{app:completion}
\subsection*{Convention and theorem}

A structural erasure of uv chooses either no closed vertex, or one closed vertex x distinct from u,v, and a partition of the remaining vertices into two nonempty sides for which uv is the sole crossing edge. There are no prescribed side sizes. A graph is structurally erasable if all edges admit successive such erasures. A structurally erasable graph on q\(\ge\)2 vertices satisfies the local bound m\(\le\)2q-3 whose short induction is given below; the same bound holds for every induced vertex subset of order at least two by restriction of an erasure order. A graph meeting all these local bounds with m=2q-3 is called (2,3)-tight.

\textbf{Completion theorem.} Every structurally erasable graph G on a fixed vertex set of order q\(\ge\)2 is a spanning subgraph of a structurally erasable (2,3)-tight graph on that same vertex set. Consequently exactly 2q-3-|E(G)| edges can be added.

In particular, when |E(G)|=2q-4, precisely one edge can be added. This includes the q=2 empty graph. Thus the structurally erasable deficit-one graphs are exactly the one-edge deletions of structurally erasable tight graphs.

\subsection*{Two elementary closure facts}

First, restriction of a full structural erasure order to an induced vertex set remains a structural erasure order after skipping edges outside that set. A closed vertex outside the set becomes a cut with no closed vertex. For each retained target its two endpoints still lie on opposite sides, and no new crossing edge is introduced.

Second, suppose two structurally erasable graphs A and B share exactly one vertex x, and an edge uv is added with u in A-x and v in B-x. Closing x erases uv. One can then erase A structurally and then B. For an A-witness closing y\(\ne\)x, put every vertex of B-x on the side containing x; no B-edge crosses. For an A-witness closing x, place all of B-x on either side. The same rule applies when an A-witness closes no vertex. After A is empty its isolated vertices do not interfere with any B-witness. This proves the required gluing closure even when side sizes differ.

A degree-two extension of a structurally erasable graph is structurally erasable: if a new vertex u is adjacent to distinct vertices v,b, close b to erase uv, then close v to erase ub, and continue in the old graph. This also supplies the two-vertex-to-three-vertex boundary case.

\subsection*{Self-contained structural upper bound}

Put f(1)=0 and f(q)=2q-3 for q\(\ge\)2. Induct on the graph order. At order two the bound is immediate. For a disconnected graph apply induction to its components: at least two nonsingleton components give at most 2q-6 edges, one nonsingleton component with isolates gives at most 2q-5, and an edgeless graph satisfies the bound directly. For a connected graph with a bridge, its component orders p,r satisfy p+r=q. Their restricted graphs are structurally erasable, so the count is at most f(p)+f(r)+1: at most 2q-4 when one side is a singleton, or 2q-5 when both have order at least two. For a connected bridgeless graph, the first structural witness closes x and has two nonempty sides. Its induced children have orders p,r\(\ge\)2 with p+r=q+1, are structurally erasable by restriction, and together with the single target edge cover every edge exactly once. Hence m\(\le\)f(p)+f(r)+1=2q-3. This proves the bound and, by restriction, its local form.

\subsection*{Inductive proof}

We prove the completion theorem by induction on q. At q=2 add the unique possible edge if it is missing. For q>\allowbreak{}2, first suppose G is connected.

If G has no bridge, its first structural erasure must close a vertex x. Its sole crossing edge uv splits V(G)-\{x\} into nonempty sets S,T. Let A=G[S union \{x\}] and B=G[T union \{x\}]. Both are structurally erasable by restriction; both have fewer than q vertices. Inductively complete A and B to structurally erasable tight graphs A',B'. They share only x, so their edge sets are disjoint. Keep the original edge uv. The new graph is structurally erasable by the gluing closure, and its edge count is

\begin{quote}\small (2|A|-3)+(2|B|-3)+1 = 2(q+1)-5 = 2q-3.\end{quote}

The local bound for a structurally erasable graph makes this graph tight.

If G has a bridge uv, let A and B be its two components after removing that edge, with u in A and v in B. Complete each nonsingleton component inductively. If both have order at least two, choose a in A-\{u\} and b in B-\{v\}, and add edges ub and av. The three cross-links are now uv,ub,av. Regard this as A' and the degree-two extension B'+u, sharing u, together with edge av. Closing u erases av, and the gluing closure proves structural erasability. The edge count is

\begin{quote}\small (2|A|-3)+(2|B|-3)+3 = 2q-3.\end{quote}

If one component is the singleton u, complete the other component B and add a second neighbor b\(\ne\)v for u. This is a degree-two extension with 2q-3 edges. The case of two singleton components was the base q=2.

Finally suppose G is disconnected. Complete every nonsingleton component inductively. Combine two completed components at a time. If both have order at least two, choose distinct u,a in the first and v,b in the second, and add the three links uv,ub,av. The preceding bridge construction and its gluing proof apply exactly. If one component is a singleton, attach it to two distinct vertices of the other component. If both are singletons, join them by one edge. Each merge gives a structurally erasable tight graph on the combined vertex set. Repeating merges gives the desired completion of all of G.

Every added edge in this proof was absent from G: it is either inside a recursively completed induced child, or one of the specified new edges between separate components of a cut. The graph remains simple. Induction and the local structural bound prove the theorem.

\section{Full width and bounded-side lifting details}\label{app:width-details}
\subsection*{Bounded witness-side lifting and exact-width-three cores}

Target 4 candidate WSL-1, 6 October 2026 UTC. This is a general construction and structural method. It does not assert a new optimal weak-saturation value.

\subsection*{Conventions}

A structural erasure of an edge uv omits either no vertex or one vertex x distinct from u,v, and partitions all remaining vertices into two sides with uv as their sole crossing edge. Isolated vertices remain in the fixed vertex set. The witness width is the smaller side size. Define w(B) as the minimum possible largest witness width over all full structural erasure orders of B; put w(B)=infinity if there is no full order, and w(B)=0 for an edgeless graph.

A full (s,t)-erasure on n=s+t+1 vertices uses exactly one omitted vertex and side sizes s,t at every step. Its ordinary complement admits an edge-addition order in which every added edge completes a new copy of $K_{s,t}$ on the two sides. Under the initial-freeness convention of this paper, weak saturation additionally requires that every initial prescribed cut have at least one erasure-complement edge crossing it.

A maximum 2-degenerate graph of order r\(\ge\)2 is a 2-degenerate graph with 2r-3 edges. It can be peeled to $K_2$ by successive degree-two vertices, and rebuilt from $K_2$ by adding a vertex with two distinct old neighbors. This follows from the standard 2-degenerate edge bound: removing a vertex of degree at most two must remove exactly two edges while r\(\ge\)3, leaving another maximum graph. Graphs of order at least three in this class are 2-connected by induction under these extensions.

\subsection*{1. Exact lifting equivalence}

Let s\(\ge\)2 and t\(\ge\)s+2. Let C be any maximum 2-degenerate graph on s+2 vertices, and let B be any graph on t-1 vertices, disjoint from C. Then

\begin{quote}\small C disjoint-union B is fully (s,t)-erasable\end{quote}
        if and only if
\begin{quote}\small w(B)\(\le\)s.\end{quote}

The necessity holds for any graph C on s+2 vertices, without a degeneracy assumption.

For necessity, restrict every B-target witness of a full (s,t)-order to the vertex set B, and skip all C targets. If the omitted vertex belongs to B, retain it; otherwise the restricted structural witness omits no vertex. The target remains the sole crossing B edge. Its intersection with the original s-side has size at most s, so the smaller restricted side has size at most s. Every B edge is erased, proving w(B)\(\le\)s.

For sufficiency, first erase C and produce s+2 isolates. Maintain a live maximum 2-degenerate C graph and h old isolates, with |C\_\allowbreak{}live|+h=s+2. For a degree-two ear p with neighbors u,v:

\begin{itemize}[leftmargin=*]
\item Erase pv, omit u, take S=(C\_\allowbreak{}live minus \{p,u\}) together with the h isolates, and T=B together with p.
\item Erase pu, omit v, take S=(C\_\allowbreak{}live minus \{p,v\}) together with the h isolates, and T=B together with p.
\end{itemize}

Both side sizes are s,t. Only the displayed target crosses; p becomes isolated. Continue until C\_\allowbreak{}live=$K_2$, with edge uv and h=s. Omit any B vertex x; put u and s-1 C isolates in S, and v, the one remaining old C isolate, and B minus x in T. This erases uv, leaving all s+2 C vertices isolated.

Now take a width-at-most-s structural order of B. Orient each witness so its chosen side U has k\(\le\)s vertices.

If its omitted vertex x belongs to B, retain x and pad U with s-k C isolates. The other B side has t-2-k vertices and receives 2+k remaining isolates, giving size t.

If the structural witness omits no vertex, omit one C isolate outside the padding. Pad U with s-k of the other isolates. The other B side has t-1-k vertices and receives 1+k isolates, giving size t. There is always an available isolate to omit because at most s of the s+2 were used as small-side padding.

Every added vertex is isolated, so each target remains the sole crossing edge. This proves full erasure.

The implication is exact for the fixed C construction. It is not a claim that all (s,t)-erasable graphs admit this disjoint decomposition.

\subsection*{2. Initial freeness and edge count}

If t\(\ge\)s+3 and B is 2-connected, the complement of C disjoint-union B is initially $K_{s,t}$-free. After omitting a C vertex, the connected components have orders s+1 and t-1, both greater than s. After omitting a B vertex, their orders are s+2 and t-2, again greater than s. A zero-crossing s-side would have to be a union of whole connected components, and none can fit.

At t=s+2 initial freeness fails for this disjoint construction: omit any B vertex and take B minus that vertex as the s-side, and all C as the t-side. This is a zero-crossing cut. The full-erasure equivalence still holds.

The erasure complement has 2s+1+|E(B)| edges. When B is structurally tight, |E(B)|=2(t-1)-3, so it has 2s+2t-4 edges. The initially free weakly saturated graph consequently has

\begin{quote}\small binomial(s+t+1,2) - (2s+2t-4)\end{quote}

edges. This is a construction bound, two erasure-complement edges below the prior one-edge-gap threshold. No numerical optimality is inferred.

In particular, a maximum 2-degenerate B has a singleton-witness order, so the full-erasure construction works for every t\(\ge\)s+2. The older ceiling t\(\le\)2s+2 was needed only when no witness-width information was available.

\subsection*{3. Every order at least seven has a tight 2-connected core of exact width three}

For every q\(\ge\)7 construct B\_\allowbreak{}q as follows. Choose p in \{4,5,6\} and k\(\ge\)1 so q=p+3k. Use a base fan F\_\allowbreak{}p: a path on p-1 vertices plus a hub adjacent to the whole path. Designate one path endpoint x as a common hinge and the opposite endpoint z\_\allowbreak{}0 as the terminal.

Add k diamond modules F\_\allowbreak{}4. Each is a path x,u\_\allowbreak{}i,z\_\allowbreak{}i with its own hub h\_\allowbreak{}i; modules share only x. Choose any tree on module indices \{0,...,k\}, rooted at the base module, and add an edge z\_\allowbreak{}i z\_\allowbreak{}j for each tree edge ij.

There are q=p+3k vertices and

\begin{quote}\small (2p-3)+5k+k = 2q-3\end{quote}

edges.

Every vertex has degree at least three. The hinge has degree 2(k+1)\(\ge\)4. Every terminal has its two fan neighbors plus at least one tree neighbor. Interior path vertices and diamond hubs have degree three; the base hub has degree p-1\(\ge\)3.

The graph is 2-connected. Omitting the hinge leaves connected fan remnants joined by the terminal tree. Omitting any other vertex leaves each affected fan connected and all fans still joined through the hinge.

\subsection*{A full width-three structural order}

Choose a leaf diamond in the current rooted tree. Omit x and erase its parent link, with that diamond's three nonhinge vertices as the small side; put all other vertices, including earlier isolates, on the other side. The link is the sole crossing edge.

After removing the link, erase that diamond while retaining the hinge. More generally, a fan with hinge at one path endpoint has a root-preserving singleton order: peel the opposite path endpoint r with neighbors a and hub h, first erasing ra while omitting h, then erasing rh while omitting a. The singleton side is always \{r\}; all other current vertices are opposite. If a=x, the second witness omits x. This does not erase its outside edges or remove x from the fixed graph; the rooted peeling preserves the hinge and outside graph throughout. Continue toward x. The final hub-x edge is a bridge with singleton hub side and no omitted vertex. Outside edges meet the fan only at x, so they never create an additional singleton crossing.

The diamond's three nonhinge vertices are now isolated. Repeat with leaf diamonds until only the base module remains. Erase the base fan by the same singleton order. Thus w(B\_\allowbreak{}q)\(\le\)3.

\subsection*{Width at most two is impossible}

In any graph of minimum degree at least three, no initial structural erasure can have a side W of size one or two. If one outside vertex is omitted, edges incident with W consist of at most |W|(|W|-1) internal degree contributions, |W| edges to the omitted vertex, and the sole crossing edge. Therefore

\begin{quote}\small 3|W| <= sum\_\allowbreak{}\{v in W\} deg(v) <= |W|\ensuremath{^2}+1,\end{quote}

which is false for |W|=1 or 2. The no-omitted-vertex case has an even smaller upper bound. Consequently w(B\_\allowbreak{}q)\(\ge\)3.

Hence B\_\allowbreak{}q is structurally tight, 2-connected, has minimum degree at least three, is not 2-degenerate, and has exact witness width three, for every q\(\ge\)7. The q=7 case is the archived G7, up to relabeling. The construction also subsumes tree assemblies of multiple G7 cores.

\subsection*{4. Unbounded two-fan lifting families}

For every s\(\ge\)3 and t\(\ge\)max(8,s+3), choose any maximum 2-degenerate C on s+2 vertices and the core B\_\allowbreak{}(t-1) above. Then w(B\_\allowbreak{}(t-1))=3\(\le\)s, so the disjoint erasure complement has a full (s,t)-order and its ordinary complement is initially $K_{s,t}$-free.

The range of t is unbounded for each fixed s\(\ge\)3, and the large core can have minimum degree at least three at every order. This extends the old ceiling t\(\le\)2s+2 without relying on degree-two additions to a fixed core. It makes no claim about the optimal weak-saturation value.

For s=2, the width-three family cannot lift through this particular disjoint C construction, by the necessary width condition. Maximum 2-degenerate width-one cores still give the preceding all-t construction. No impossibility for other graph classes is asserted.

\subsection*{The sharp uniform order range for the disjoint lifting construction}

Target 4 supplement WSL-2. This refines the previous t\(\le\)2s+2 ceiling by one and identifies a structural obstruction immediately beyond it. It concerns the fixed disjoint construction, not the optimal weak-saturation value.

Use the conventions and exact equivalence in PROOF\_\allowbreak{}BOUNDED\_\allowbreak{}WITNESS\_\allowbreak{}SIDE\_\allowbreak{}LIFTING.md, SHA256 3ff33c96\allowbreak{}3cb8567d\allowbreak{}63d81f75\allowbreak{}41ae5e73\allowbreak{}7fb8591f\allowbreak{}a9cbf200\allowbreak{}b66c6cc8\allowbreak{}281e1bba.

\subsection*{1. Every structural order admits a universal side bound}

For every structurally erasable graph B of fixed order q\(\ge\)3,

\begin{quote}\small w(B) <= floor((q-1)/2).\end{quote}

Take any full structural order. A witness with one omitted vertex already has q-1 total side vertices and satisfies the bound. A witness with no omitted vertex has smaller side at most floor(q/2).

Only an even q with two sides of size q/2 can exceed the claimed bound. In that case q\(\ge\)4, so either side contains a vertex other than its target endpoint. Omit such a vertex x from one side. The target endpoints remain, no crossing edge is added, and the original target remains the sole crossing edge. The side sizes become q/2-1 and q/2. This modifies only the witness, not the graph, so the existing order remains valid at every later step.

For odd q every no-omission witness already fits. The q=2 graph $K_2$ is excluded from this formula: its only witness has width one.

\subsection*{2. The arbitrary-core theorem extends through t=2s+3}

Let s\(\ge\)2 and s+2\(\le\)t\(\le\)2s+3. Let C be any maximum 2-degenerate graph on s+2 vertices, and let B be any structurally erasable graph on t-1 vertices. Since q=t-1\(\ge\)3 and

\begin{quote}\small floor((q-1)/2) = floor((t-2)/2) <= s,\end{quote}

the lifting equivalence gives a full (s,t)-erasure of C disjoint-union B.

If additionally t\(\ge\)s+3 and B is 2-connected, its ordinary complement is initially $K_{s,t}$-free. The t=s+2 initial-freeness failure remains exactly as in the primary theorem.

When B is tight, the erasure complement has 2s+2t-4 edges. The ordinary complement therefore supplies the same numerical construction bound as the earlier class, now with one more universally allowed large-core order. No optimal numerical value is inferred.

\subsection*{3. This uniform range is sharp, even for tight 2-connected cores}

Use H\_\allowbreak{}w from engine/PROOF\_\allowbreak{}INTRINSIC\_\allowbreak{}WITNESS\_\allowbreak{}WIDTH.md, SHA256 050df18d\allowbreak{}20868f14\allowbreak{}e0515198\allowbreak{}6e384572\allowbreak{}077c8aea\allowbreak{}7fc8e912\allowbreak{}83bf6cf2\allowbreak{}9d4cc91d. It consists of two fans F\_\allowbreak{}(w+1) sharing one path endpoint, plus a crosslink between their opposite path endpoints. For w\(\ge\)3 it is tight, 2-connected and has exact width w. The only initial structural target/omission pair is the crosslink with the common endpoint omitted; its two bridge sides each have w vertices. After that target, singleton fan peeling completes the order.

For any s\(\ge\)2, set w=s+1. H\_\allowbreak{}(s+1) has order 2s+3. At t=2s+4 its order is t-1 and its width is s+1, so the exact lifting necessity proves C disjoint-union H\_\allowbreak{}(s+1) cannot have a full (s,t)-erasure for any graph C on s+2 vertices.

The obstruction persists at every larger t. Add t-(2s+4) degree-two ears to H\_\allowbreak{}(s+1), each with two distinct old core neighbors. These extensions preserve 2-connectivity and tightness. They have width exactly s+1:

\begin{itemize}[leftmargin=*]
\item Upper bound: erase the added ears by singleton witnesses, then replay the H\_\allowbreak{}(s+1) order, putting all ear isolates on the large side.
\item Lower bound: restricting any width-at-most-k order to an induced subgraph, skipping absent targets and retaining an omitted vertex only when it belongs to that subgraph, cannot increase witness widths. The induced H\_\allowbreak{}(s+1) therefore forces width at least s+1.
\end{itemize}

Thus for every t\(\ge\)2s+4 there is a tight, 2-connected structurally erasable B of order t-1 for which this disjoint construction fails. For maximum 2-degenerate C as in the lifting construction, the ordinary complement of C disjoint-union B is nevertheless initially free when t\(\ge\)s+3. Initial freeness alone does not imply that the missing edges can all be erased.

The range t\(\le\)2s+3 is consequently the largest uniform order range in which arbitrary structurally erasable B cores always lift. Specific bounded-width cores, including the exact-width-three family at every order, lift for arbitrarily large t.

\subsection*{4. Assurance and dependencies}

The universal cap proof and lifting corollary are elementary and use no census. The sharpness direction uses the explicitly written all-w fan-pair proof and induced-restriction/ear stability. Independent literal replay and finite controls corroborate representative instances but do not replace these symbolic arguments.

The theorem is scoped to this disjoint framework. It asserts neither a weak-saturation lower bound for all hosts nor a publication-priority claim. AI review and specialist human review are distinct.

\subsection*{Intrinsic structural witness width}

Claim TF-W1 (internal theorem candidate). Graphs are finite, simple, and undirected, with a fixed vertex set that includes isolated vertices. A structural witness for deleting a present edge e consists of either no omitted vertex or one omitted vertex x distinct from the endpoints of e, and two nonempty sides partitioning all remaining vertices, with e the entire crossing-edge set. Its width is the smaller side cardinality. The intrinsic width sigma(G) is the minimum, over complete structural edge-erasure orders, of the largest witness width. Put sigma(G)=0 for an edgeless graph and infinity if no complete order exists.

\subsection*{1. Monotonicity removes the order-search problem}

A witness for edge e remains valid after any other edges are removed: its crossing set remains exactly \{e\}. This is the only monotonicity needed; vertex sets stay fixed.

If a graph has a complete width\(\le\)k order and f is any currently legal width\(\le\)k deletion, delete f first and then replay the original order, skipping its original f step. At every retained step its original sole crossing target is still present and no new crossing edge has been added. Hence an arbitrary admissible deletion cannot destroy completion at a fixed width threshold.

Consequently a greedy algorithm that repeatedly chooses the least width of any currently legal witness yields the exact intrinsic width. If sigma(G) is finite, after every prefix the graph still admits a width\(\le\)sigma(G) completion, so its least available width is \(\le\)sigma(G). The algorithm completes and its maximum chosen width is \(\le\)sigma(G). Its emitted complete order supplies the reverse inequality. If it stops with edges left, the residue has no legal witness at any width; an assumed original completion could be replayed through the prefix by the same splice argument and gives a contradiction. Thus stopping certifies sigma(G)=infinity.

This is a bottleneck optimization intrinsic to the structural witness language. It does not claim an optimization algorithm for ordinary weak saturation hosts or arbitrary graph completion orders outside this language.

\subsection*{2. Minimum width from omitted-vertex bridges}

Fix an omitted vertex x, or omit no vertex, and write H=G-x or H=G. An edge admits a sole-crossing partition iff it is a bridge of H. If the endpoint components of H-e are A and B, every witness side containing an endpoint must contain its whole corresponding component; every other component may be placed wholly on either side. Therefore every witness has smaller side size at least min(|A|,|B|). That bound is attained by taking whichever of A,B is smaller as one side and putting all other components on the opposite side. Nonempty endpoint components ensure both sides are nonempty, and x is outside them.

For each choice of x, a Tarjan DFS lists all bridges and their two endpoint-component orders. Taking the minimum over all choices gives the globally least witness width. The production implementation uses the tuple (width, lexicographic edge index, omitted vertex with no-omission coded -1, side bitmask) for deterministic ties. At most m edges are erased. This gives O(m n(n+m)) adjacency-list operations and polynomial storage. The provided bitmask Python proof-of-concept also constructs the O(n\ensuremath{^2}) complete edge index and uses recursive DFS; practical very large instances require the usual recursion/resource engineering. This implementation limitation is separate from the polynomial graph algorithm theorem.

A certificate can be replayed independently by direct crossing checks and by deleting each candidate edge and testing endpoint connectivity for all omitted-vertex choices. A terminal residue is independently checked for absence of all such bridges.

\subsection*{3. The first two thresholds are exactly two-degeneracy}

A graph is 2-degenerate if every nonempty vertex-induced subgraph has a vertex of degree at most2. Then it has a complete width\(\le\)1 order: choose a degree2 vertex v, close one of its neighbors and erase its other incident edge with singleton side \{v\}; erase its remaining degree1 edge with no omitted vertex and singleton side \{v\}. Continue after removing its incident edges; degree0 vertices need no moves. For degree1 vertices directly use the no-omission singleton witness.

Conversely, suppose a graph has a nonempty3-core K, that is, an induced subgraph of minimum degree at least3. Consider the first deleted edge of K in an alleged width\(\le\)2 order. Immediately before that deletion all edges of K are still present. Orient the smaller side U and put W=U intersect V(K), so 1<=|W|\(\le\)2 because a crossing target edge of K has endpoints on opposite sides. The total degrees within K of W are at least3|W|. Yet internal W edges contribute at most |W|(|W|-1), edges to the one omitted vertex at most |W|, and the unique crossing edge at most1. Thus the total is at most |W|\ensuremath{^2}+1, which is2 or5 for |W|=1 or2, less than3 or6. Contradiction.

Therefore sigma(G)\(\le\)1 iff sigma(G)\(\le\)2 iff G is 2-degenerate. A nonempty 2-degenerate graph has sigma=1; an edgeless graph has sigma=0. In particular no graph has intrinsic width exactly2.

The same counting argument gives a useful general obstruction: width at most $k$ implies degeneracy at most $\max\{2,k\}$. For $k\ge2$, use a hypothetical $(k+1)$-core and $1\le w=|W|\le k$. Its degree sum is at least $(k+1)w$ but at most $w^2+1$; for $w=1$ the latter is $2<k+1$, and for $w\ge2$ the difference $w(k+1-w)-1$ is positive. This is necessary only: $K_4$ has degeneracy three and infinite width.

\subsection*{4. An explicit family of every finite width w\(\ge\)3}

This family was suggested and proof-aware reviewed by the parent agent. Let F\_\allowbreak{}(w+1) be a fan: a hub joined to every vertex of a path on w vertices. Take two such fans sharing just one path endpoint x. Let z1,z2 be their opposite path endpoints, and add the edge z1z2. Call the result H\_\allowbreak{}w.

H\_\allowbreak{}w has q=2w+1 vertices and e=4w-1=2q-3 edges, minimum degree at least3, and is 2-connected. For example w=3 gives the archived seven-vertex G7 after relabelling.

Every edge lies on a cycle after omitting any vertex other than x:

\begin{itemize}[leftmargin=*]
\item If a hub is omitted, its surviving whole path joins x to its opposite endpoint. That path, the crosslink, and an x-to-opposite-endpoint path through the other fan form a cycle covering every surviving edge of the hubless module. Other-module edges lie on triangles.
\item If an opposite endpoint is omitted, the crosslink disappears and both remaining fan modules have all their edges on triangles, meeting at x. Their union may have x as a cut vertex but has no bridges.
\item If an interior path vertex is omitted, the affected module splits into two hub-attached path segments. Every segment of length at least2 has all internal edges and hub spokes on triangles. A segment of length1 can only be \{x\} or \{z\_\allowbreak{}i\}; its hub edge lies on the cycle running from x through the hub/right segment to z\_\allowbreak{}i, across the crosslink, and through the other fan to x. Thus no surviving edge is a bridge. The other fan remains covered by triangles.
\end{itemize}

The original graph also has every edge on a cycle. After omitting x, each module is F\_\allowbreak{}w on w vertices and is bridgeless because w\(\ge\)3. The crosslink is the only bridge, and its endpoint components each have orderw. Hence the only initial legal target/omitted-vertex pair is (z1z2,x), and every initial witness has widthw. This proves sigma(H\_\allowbreak{}w)\(\ge\)w.

Delete that crosslink with omitted vertex x. The remaining graph is two fans sharing one path endpoint, and is 2-degenerate: peel each path from its opposite end toward x, then erase its hub edge. It has a width1 completion by Section3. Thus sigma(H\_\allowbreak{}w)=w for every integerw\(\ge\)3.

This supplies strict obstructions for every bounded-side parameter: H\_\allowbreak{}(s+1) is structurally erasable but has no complete width\(\le\)s order. Combined with the separate lifting equivalence for C\_\allowbreak{}(s+2) disjoint-union B\_\allowbreak{}(t-1), it cannot serve as such a bounded-side core. In contrast H\_\allowbreak{}s has exact width s. These statements concern the specified structural/disjoint-block framework; no lower bound on all ordinary hosts follows.

\section*{Tools, computation and assurance}
Robert Barritz directed the research and controls release and corrections. OpenAI ChatGPT and Codex systems materially assisted formulation, proof construction, adversarial examination, code, examples, literature comparison and exposition. These roles do not imply human specialist verification. No qualified human technical assessment or formalization is recorded. Prospective specialist understandability was assessed through standalone definitions and proofs, scoped AI audits and separate checking implementations; no actual specialist reading is claimed.

The consolidated V2/V3 proof-aware reviews and the later fresh-context statement-only attack have distinct records. The initial Rademacher and Two-Fan reports were frozen before any proposed proof exposure. The reviewer used the same Codex AI system in a fresh context; no different-model or human review is claimed. Later inspection of the lift proof and the shorter six-support argument is proof-aware. The blind attempt did not universally rederive every theorem, and its finite absence of counterexamples is not universal verification. Original V3 and candidate.1 files remain frozen. This derivative retains their written proofs, with one explicit parameter clause added to the graph gadget proposition.

The work combines written arguments, retained exact certificates and bounded local checks. The latter corroborate finite domains; they do not prove arbitrary-parameter results. Larger historical covers and interval quadrature retain their declared trust obligations and were not recomputed for release preparation. No new unbounded or remote scientific workload was run. Exact commands, scope, outputs, source identities and deeper reproduction instructions accompany the paper. Mathematical status, evidential basis and review record are recorded separately. Global Rademacher threshold extensions and broader graph attachment claims remain outside the stated results.

Technical support remains in the paper-specific edition 2.0-candidate.1 support archive, whose exact identity is listed in the dated audit supplement. The supplement \texttt{RADEMACHER\_\allowbreak{}TWOFAN\_\allowbreak{}STATEMENT\_\allowbreak{}AUDIT\_\allowbreak{}20261010.zip} binds the pre-correction paper files, initial reports, later exposure, scope clarification and current Public Research Assurance Records. Start with its \texttt{README.md}. The exact standard and blank Control Sheet are at \url{https://doi.org/10.5281/zenodo.23219997}. The dated literature screen is bounded; search silence and AI agreement do not establish worldwide novelty. This paper was published on Zenodo on 10 October 2026: \url{https://doi.org/10.5281/zenodo.23287055}. The human author controls subsequent corrections. Publication-status corrections and their exact sources are recorded in \texttt{RADEMACHER\_\allowbreak{}TWOFAN\_\allowbreak{}PUBLICATION\_\allowbreak{}STATUS\_\allowbreak{}CORRECTION\_\allowbreak{}20261010.zip}.

Original contributed material is intended for CC0 1.0 Universal. Historical attributed files retain separately listed notices; external papers and software are linked rather than relicensed. Questions and credible corrections may be sent through \url{https://tally.so/r/XxVr7O}. The public supplement records material omissions and their effects on inspectability.

\end{document}